\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,color}
\definecolor{ink}{rgb}{.08,.24,.31}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={Arithmetic and reversal of Hermite Mehler kernels}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\He}{\mathrm{He}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\partial}

\newcommand{\bx}{\binom{\ell}{2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Arithmetic and reversal of\\[3pt] Hermite Mehler kernels\par}
\medskip
{\normalsize Submitted by Lukas Koebis\par}
\smallskip
{\small 17 December 2026}
\end{center}
\begin{abstract}
We prove the moment identities of Kuznetsov and Yuan for arbitrary deletion sets and the stronger integrality assertion in their Conjecture 1.9. In fact, we determine the greatest common divisor of all coefficients after rescaling the spatial variables. A first-order Darboux relation gives a recursion at spatial infinity over the integers. It proves polynomiality, gives congruences for arbitrary moduli and yields a reversal identity under reflected complementation of the deletion set. Reversal recovers the closed coefficient formula of Kuznetsov and Yuan. Our congruence for Wronskian Hermite polynomials removes the coprimality hypothesis of Grosu and Grosu. The same shift law extends to Wronskians of an integral class of Appell sequences.
\end{abstract}

\section{Two questions about the connection polynomials}
Let $H_j$ denote the physicists' Hermite polynomials, generated by $\exp(2xt-t^2)=\sum_{j\ge0}H_j(x)t^j/j!$. For $K=\{k_1<\cdots<k_\ell\}\subset\Z_{\ge0}$ put
\[
 W_K=\Wr(H_{k_1},\ldots,H_{k_\ell}),\quad
 \pi_K(t)=\prod_{k\in K}(t-k),\quad
 \Delta_K=\prod_{a<b}(k_b-k_a).
\]
Write $W_{K,n}$ for the same Wronskian with $H_n$ appended. Empty determinants and products equal one. We define the connection polynomials by $Q_K(z,x,y)=\sum_{j\ge0}Q^K_j(x,y)z^j$, where
\begin{equation}\label{def}
 Q_K(z,x,y)
 =\left(\sum_{n\notin K}\frac{z^n W_{K,n}(x)W_{K,n}(y)}
 {2^{n+\ell}n!\,\pi_K(n)}\right)
 \bigg/\left(\sum_{n\ge0}\frac{z^n H_n(x)H_n(y)}{2^n n!}\right),
\end{equation}
and $n$ runs over nonnegative integers. All series may be read formally at $z=0$.

Pupasov-Maksimov~\cite{pm} treated deletions in consecutive pairs. Kuznetsov and Yuan~\cite[Theorem~1.1]{ky} proved polynomiality for arbitrary positive deletion sets and posed four conjectures. Their subsequent paper~\cite[Theorem~3 and pp.~10--11]{ou} proves Conjectures 1.7 and 1.8 and integrality after replacing $(x,y)$ by $(x/2,y/2)$. The following theorem proves the stronger form of Conjecture~1.9 in~\cite{ky} and determines the exact divisor.

\begin{theorem}\label{content}
Put $d=\sum_{k\in K}k-\bx$. Then
\[
 \boxed{\displaystyle
 \frac{Q_K(z,X/2,Y/2)}{2^{\ell(\ell-1)}\Delta_K^2}\in\Z[z,X,Y].}
\]
The coefficient of $X^dY^d$ in the quotient is $z^\ell$. Thus the displayed denominator is the exact content of the rescaled polynomial, taken over all three variables.
\end{theorem}

\newpage
For the moments, put $V=W'_K/W_K$, $\omega=V'$ and $\Omega=(V(y)-V(x))/(y-x)$.
\begin{theorem}\label{mom}
With $N=\max K$ for nonempty $K$, the degree in $z$ is $N+1$. For $K=\varnothing$ the polynomial is one. For all $K$,
\begin{align*}
 \sum_j Q^K_j &= W_K(x)W_K(y),\\
 \sum_j j Q^K_j &= W_K(x)W_K(y)(\ell-\Omega),\\
 \sum_j j^2 Q^K_j &= W_K(x)W_K(y)
 \left((\ell-\Omega)^2+\frac{\omega(x)+\omega(y)-2\Omega}{(y-x)^2}\right).
\end{align*}
The right sides are interpreted by polynomial continuation at apparent poles.
\end{theorem}
These identities are Conjecture 1.6 of~\cite{ky}. The argument below uses rational identities and therefore needs no restrictions on real zeros of $W_K$.

\section{Monic normalization and a Darboux step}
Use $\He_n(X)=2^{-n/2}H_n(X/\sqrt2)$ and let
\[
 F_K(X)=\frac{\Wr(\He_k:k\in K)(X)}{\Delta_K},\qquad
 c_K=2^{(\sum_{k\in K} k+\bx)/2}\Delta_K .
\]
Taking leading terms shows that $F_K$ is monic of degree $d$, and the chain rule gives $W_K(x)=c_K F_K(\sqrt2 x)$. We use the integrality $F_K\in\Z[X]$ of Bonneux, Hamaker, Stembridge and Stevens~\cite[Corollary~7.1]{bhss}. Their partition has parts $k_{\ell+1-i}-\ell+i$. Zero parts may be removed, since a first column $\He_0=1$ gives $F_{\{0\}\cup(L+1)}=F_L$ by expansion and $\He'_j=j\He_{j-1}$.

Define $B_K$ and $P_K$ by
\[
 Q_K(z,x,y)=c_K^2 B_K(z,\sqrt2 x,\sqrt2 y),\qquad
 B_K(z,X,Y)=F_K(X)F_K(Y)P_K(z,X,Y).
\]
Write $\phi_{K,n}$ for the ratio of the appended to the original Wronskian of the monic polynomials, without Vandermonde normalization. Thus $\phi_{K,n}=\pi_K(n)F_{K\cup\{n\}}/F_K$ for $n\notin K$. In these variables \eqref{def} becomes
\begin{align}
 M P_K&=\sum_{n\notin K}\frac{\phi_{K,n}(X)\phi_{K,n}(Y)}{n!\,\pi_K(n)}z^n,
 \label{series}\\
 M&=\frac{\exp\!\left((2zXY-z^2(X^2+Y^2))/(2(1-z^2))\right)}
 {\sqrt{1-z^2}} .\notag
\end{align}
Here we used the classical Mehler formula. Each $z$-coefficient of $B_K$ is already a polynomial in $X,Y$ over $\mathbb Q$, by formal division by $M$.

\newpage
\begin{lemma}\label{step}
For $K=L\cup\{k\}$ with $k\notin L$, put $u=(\log(F_K/F_L))'$, where logarithmic derivatives denote rational functions. Then
\begin{equation}\label{rec}
 P_K=zP_L+\frac{1-z^2}{Y-zX}
 \left[(\dd_Y+u(Y))P_K+(\dd_X-u(X))P_L\right].
\end{equation}
For given $P_L$ there is at most one rational solution in $\C(z,X,Y)$.
\end{lemma}
\begin{proof}
Set $v=F'_L/F_L$, $A=\dd_X-u$, $A^*=-\dd_X+X-u$ and
$T_L=-\dd_X^2+X\dd_X+|L|-2v'$. We claim $T_L\phi_{L,n}=n\phi_{L,n}$ for $n\notin L$. Start with the Hermite equation at $L=\varnothing$. The Wronskian quotient identity gives $A\phi_{L,n}=\phi_{K,n}$. Indeed, for $f=\phi_{L,k}$ and $g=\phi_{L,n}$ the expression $(fg'-f'g)/f$ is the appended Wronskian ratio by the two-row determinant identity (Jacobi's identity). Reordering the seed columns changes both signs together.

Since $f$ is proportional to $F_K/F_L$, the induction hypothesis at $k$ gives
\begin{equation}\label{ric}
 u'+u^2-Xu+2v'=|L|-k .
\end{equation}
Direct multiplication now gives $A^*A=T_L-k$ and $AA^*=T_K-k$, proving the claim by intertwining. In particular $A^*\phi_{K,n}=(n-k)\phi_{L,n}$. Applying $A^*$ in $Y$ to \eqref{series} gives the same series as applying $A$ in $X$ to the series for $L$, because $A\phi_{L,k}=0$. Dividing by $M$ gives
\begin{equation}\label{op}
 (a-\dd_Y-u(Y))P_K=(za+\dd_X-u(X))P_L,\qquad a=\frac{Y-zX}{1-z^2}.
\end{equation}
This proves \eqref{rec}. In a nonzero rational solution of the homogeneous equation the term $aP_K$ would have higher degree at $Y=\infty$ than either remaining term.
\end{proof}

\section{Arithmetic at infinity}
\begin{lemma}\label{arith}
We have $B_K\in\Z[z,X,Y]$, with degree at most $d$ in each spatial variable and $[X^dY^d]B_K=z^\ell$.
\end{lemma}
\begin{proof}
First expand each $z$-coefficient of $P_K$ at $Y=\infty$ over $\mathbb Q(X)$. No positive powers of $Y$ occur. To see this, induct first on $|K|$, starting with $P_{\varnothing}=1$, and then on the $z$-index. Use
\[
 (Y-zX)^{-1}=\sum_{j\ge0}z^j X^jY^{-1-j}.
\]
In \eqref{rec} the current unknown coefficient on the right occurs only under $Y^{-1}(\dd_Y+u(Y))$. This lowers the highest exponent of $Y$ by at least two, since $u(Y)=O(Y^{-1})$. All known terms have highest exponent at most zero. A positive highest exponent on the left is impossible.

\newpage
We may therefore collect the expansion in $Y^{-1}$, with coefficients in $\mathbb Q(X)[[z]]$. In fact each lies in $\Z((X^{-1}))[z]$ after expansion at $X=\infty$. Both $u(X)$ and $u(Y)$ have integral Laurent coefficients by monicity and integrality of the $F$'s. Induct on the number of seeds, then on the index $b$ of $Y^{-b}$ in \eqref{rec}. Only finitely many terms of the geometric series enter, and any contribution from $P_K$ on the right uses indices at most $b-2$. Differentiation preserves integrality. The term of index zero is $z$ times that for $L$, hence $z^\ell$.

Multiply through by $F_K(X)F_K(Y)$. Only indices $0\le b\le d$ can contribute to nonnegative powers of $Y$. Each $z$-coefficient of $B_K$ is a polynomial in $X,Y$, so this finite truncation recovers all of $B_K$, and its integral Laurent coefficients in $X$ are ordinary integral polynomial coefficients. The coefficient at $Y^d$ is $z^\ell F_K(X)$. Symmetry gives the other degree bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{content}]
Simultaneous negation of $X,Y$ fixes $B_K$ by Hermite parity in \eqref{series}. Thus $a+b$ is even in every monomial $X^aY^b z^j$. In $Q_K(z,X/2,Y/2)/\Delta_K^2$ its coefficient is the corresponding coefficient of $B_K$ multiplied by
\[
 2^{\sum_{k\in K} k+\bx-(a+b)/2}=2^{\ell(\ell-1)+d-(a+b)/2}.
\]
This proves divisibility, and the leading term in Lemma~\ref{arith} proves exactness.
\end{proof}

\paragraph{Example.}
For $K=\{1,3\}$ one has $F_K(X)=X^3$ and
\[
 B_K=3XY-3zX^2Y^2+z^2(X^3Y^3-6XY)+3z^3X^2Y^2+3z^4XY .
\]
Here $\Delta_K=2$ and the content of $Q_K(z,X/2,Y/2)$ is $16$.

\section{Reversing the connection polynomial}\label{reverse}
Fix $N\ge0$ with $K\subseteq[0,N]\cap\Z$ and set
$J=\{N-j:0\le j\le N,\ j\notin K\}$.
The Wronskian identity underlying reversal is
\begin{equation}\label{dualF}
 F_J(\ii X)=\ii^d F_K(X).
\end{equation}
Here and below $\ii^2=-1$. For completeness consider the lower triangular matrix $T(X)_{ab}=\He_{a-b}(X)/(a-b)!$ on $0,\ldots,N$, with negative indices interpreted as zero. Its inverse has entries $\ii^{a-b}T(\ii X)_{ab}$, since the generating series are $\exp(Xt-t^2/2)$ and its reciprocal. The minor on rows $K$ and columns $0,\ldots,\ell-1$ is proportional to $F_K(X)$ by the derivative formula for $\He_n$. Jacobi's complementary minor identity uses rows $\ell,\ldots,N$ and columns $K^c$ of the inverse. Reflecting both axes and transposing gives, up to constants, the corresponding minor for $J$ at $\ii X$. Both degrees equal $d$ by summation. Comparing leading terms gives \eqref{dualF}. This is the partition-transpose symmetry of Wronskian Hermite polynomials, cf.~\cite[Section~7.2]{bhss}.

\newpage
\begin{theorem}\label{dual}
For the sets $K,J$ above,
\[
 P_K(z,X,Y)=z^{N+1}P_J(1/z,\ii X,\ii Y),\qquad
 B_K(z,X,Y)=(-1)^d z^{N+1} B_J(1/z,\ii X,\ii Y).
\]
\end{theorem}
\begin{proof}
Call the right side of the first formula $D_K$. For the empty set it equals one, since for the full initial segment of length $b$ equation \eqref{rec} gives $P=z^b$ by induction with $u=0$ and uniqueness. For $K=L\cup\{k\}$ the reflected complement of $L$ is $J'=J\cup\{N-k\}$. By \eqref{dualF}, $F_{J'}(\ii X)/F_J(\ii X)$ is proportional to $F_L(X)/F_K(X)$. Thus the logarithmic derivative for the step $J\to J'$ at $\ii X$ is $\ii u(X)$.

Apply \eqref{op} to that step at $(1/z,\ii Y,\ii X)$. The multiplier $a$ becomes $\ii z a$, while differentiation in an imaginary argument contributes $-\ii$ by the chain rule. Using symmetry and cancelling $\ii$ gives
\[
 (za+\dd_X-u(X))D_L=(a-\dd_Y-u(Y))D_K.
\]
By induction and uniqueness $D_K=P_K$. Multiplication by the two Wronskians proves the second identity.
\end{proof}

\paragraph{Recovering the closed formula.}
Let $K$ be nonempty and $N=\max K$. Put $T_b=\He_b(X)\He_b(Y)/b!$ for $b\ge0$, zero otherwise. Reversal gives the following monic form of Kuznetsov and Yuan's formula~\cite[Theorem~3]{ou}, for $1\le j\le N+1$:
\begin{equation}\label{closed}
 [z^j]B_K=\sum_{u\in K}\frac{u!}{\pi'_K(u)}
 F_{K\setminus\{u\}}(X) F_{K\setminus\{u\}}(Y)
 (T_{u+1-j}-T_{u-1-j}).
\end{equation}
Indeed multiply $t^{N+1}B_K(1/t,X,Y)$ by $M(t,\ii X,\ii Y)$. By \eqref{series} and reversal, for $0\le b\le N$ its $t^b$ coefficient vanishes unless $u=N-b$ belongs to $K$. In that case $J\cup\{b\}$ is the reflected complement of $K\setminus\{u\}$. By \eqref{dualF} the coefficient is the product of the two smaller $F$'s times
\[
 (-1)^{b-|J|}\frac{\pi_J(b)}{b!}=\frac{u!}{\pi'_K(u)} .
\]
The equality follows by splitting $\prod_{v=0,\,v\ne u}^N(v-u)=(-1)^u u!b!$ over $K$ and its complement. Now $1/M(t,\ii X,\ii Y)=(1-t^2)M(t,X,Y)$, proving \eqref{closed}. Reversal bounds the degree by $N+1$, and the lone term $u=N$ for $j=N+1$ is nonzero. This proves the degree statement.

\newpage
\section{Moments without a regularity assumption}
\begin{proof}[Proof of the identities in Theorem~\ref{mom}]
Return to physicists' variables by writing $p_K=P_K(z,\sqrt2 x,\sqrt2 y)=Q_K/(W_K(x)W_K(y))$. In this section $v=W'_L/W_L$ and $u=W'_K/W_K-v$. Put $D f=(f(y)-f(x))/(y-x)$, $b=Du$, $\delta=y-x$, and $z=e^t$. Equations \eqref{ric} and \eqref{rec} become
\begin{align}
 u'+u^2-2xu+2v'&=2|L|-2k,\label{r2}\\
 p_K&=e^t p_L+R(t)\big[(\dd_y+u(y))p_K+(\dd_x-u(x))p_L\big],\notag\\
 R(t)&=\frac{1-e^{2t}}{2(y-e^t x)} .\notag
\end{align}
At zero $R,R',R''$ have values $0,-1/\delta,-2y/\delta^2$. In particular $p_K(1,x,y)=1$ by induction. Let $m,n$ denote the first and second $t$-derivatives for $L$ at zero and $m_+,n_+$ those for $K$. Differentiating gives
\[
 m_+=m+1-b,\qquad m=|L|-Dv
\]
by induction. Differentiating again yields
\[
 n_+=n+2m+1-\frac{2yb}{\delta}
 -\frac2\delta\big[(\dd_x+\dd_y)m-\dd_y b
       +u(y)(1-b)+m\delta b\big].
\]
Subtract the change in the square of the first derivative. Using
$\delta\dd_y b=u'(y)-b$ and $2\delta u(y)b-\delta^2 b^2=u(y)^2-u(x)^2$ gives
\begin{align*}
 \delta^2[(n_+-m_+^2)-(n-m^2)]
 &=-2\delta(\dd_x+\dd_y)m+2u'(y)-2b\\
 &\quad+u(y)^2-2y u(y)-u(x)^2+2x u(x).
\end{align*}
The first term on the right equals $2(v'(y)-v'(x))$. Substitution of \eqref{r2} at $x$ and $y$ therefore leaves $u'(x)+u'(y)-2Du$. Summing over successive additions to the empty set telescopes the logarithmic derivatives to $V$. Since $\dd_t$ acts as $z\dd_z$, multiplication by $W_K(x)W_K(y)$ proves all three identities. These computations took place over $\C(x,y)$, where division by $\delta$ is legitimate. The polynomial left sides give the continued values.
\end{proof}

\newpage
\section{Congruences without a coprimality condition}
Return to the monic variables. Grosu and Grosu~\cite[Theorem~8]{gg} proved a reduction formula for $F_K$ for odd moduli coprime to $\Delta_K$. Division by $\Delta_K$ appears to obstruct reduction when two indices coincide modulo a prime. We perform that division in a polynomial ring before specializing the indices.

\begin{theorem}\label{shift}
Let $m\ge2$ be an integer. If $K'$ is obtained from $K$ by replacing $k\in K$ by $k+m\notin K$, then modulo $m$ we have
\begin{align*}
 F_{K'}(X)&\equiv \He_m(X)F_K(X),\\
 B_{K'}(z,X,Y)&\equiv \He_m(X)\He_m(Y)B_K(z,X,Y).
\end{align*}
More generally, for $|K|=|S|$ and $\pi_K\equiv\pi_S\bmod m$,
\[
 B_K F_S(X)F_S(Y)\equiv B_S F_K(X)F_K(Y)\pmod m .
\]
\end{theorem}

\begin{proof}
First consider $P_K$. For fixed $\ell$ each coefficient of $z^jX^{-a}Y^{-b}$ at spatial infinity is a symmetric polynomial over $\Z$ in the $\ell$ indices. Indeed add them in any order. At each step write $u(X)=\sum_{q\ge1}h_q X^{-q}$. Equation~\eqref{ric} gives
\[
 h_1=k-|L|,\qquad h_{q+1}=[X^{-q}](u'+u^2+2v')\quad(q\ge1).
\]
Here $v$ is the sum of the preceding logarithmic derivatives $u$. This recursion makes every $h_q$ an integral polynomial in the ordered indices. The induction on $b$ in Lemma~\ref{arith}, applied to \eqref{rec}, gives the same conclusion for the coefficients of $P_K$. These polynomials are symmetric because their values are independent of the ordering on all tuples of distinct nonnegative integers. Such tuples are Zariski dense, by successive univariate interpolation.

By the fundamental theorem of symmetric polynomials over $\Z$, the coefficients therefore depend polynomially on the coefficients of $\pi_K$. If $\pi_K\equiv\pi_S$, the two expansions agree modulo $m$. Clearing the monic denominators gives the last assertion.

For the first assertion put $D_r(n)=\He_n^{(r)}/\He_n$. Its Laurent coefficients at infinity belong to $\Z[n]$. This follows for $D_1$ from the preceding recursion with $L$ empty and then from $D_0=1$ and $D_{r+1}=D_r'+D_1D_r$. Now
\[
 \frac{F_K(X)}{\prod_{k\in K}\He_k(X)}=
 \frac{\det(D_r(k_i))_{0\le r<\ell,\,1\le i\le\ell}}{\Delta_K}.
\]
Each Laurent coefficient of the determinant is an alternating polynomial in the indices over $\Z$. It is divisible by each difference $k_j-k_i$ and hence by their product, since the differences for $i<j$ are pairwise nonassociate primes in the polynomial ring. The quotient coefficients are symmetric integral polynomials.

\newpage
Consequently the displayed ratios for $K'$ and $K$ have identical expansions modulo $m$. The recurrence $\He_{n+1}=X\He_n-n\He_{n-1}$ gives
\[
 \He_{k+m}\equiv\He_m\He_k\pmod m
\]
by induction on $k$, starting at $0,1$. Multiplication by the products of the individual Hermite polynomials proves the first assertion. Since $\pi_{K'}\equiv\pi_K$, we also have $P_{K'}\equiv P_K$ at infinity. Multiplying by the two Wronskian factors proves the second assertion. All expansions involving division by a monic polynomial are valid over $\Z/m\Z$, including for composite $m$.
\end{proof}

\paragraph{Reduction along residue classes.}
For each $0\le r<m$ let $s_r$ count the elements of $K$ congruent to $r$. Form $K_0$ by taking $r,r+m,\ldots,r+(s_r-1)m$ for each nonempty class. Put $h=(\sum K-\sum K_0)/m$, where the sums are over the elements. Moving indices down by $m$ into vacancies, starting with the smallest in each class, gives
\[
 F_K\equiv \He_m^h F_{K_0},\qquad
 B_K\equiv \big(\He_m(X)\He_m(Y)\big)^h B_{K_0}\pmod m .
\]
For odd $m$ one has $\He_m\equiv X^m$. Indeed the absolute coefficient at $X^{m-2j}$ for $1\le j\le m/2$ is
\[
 \binom m{2j}(2j-1)!!=\frac{m}{2j}\binom{m-1}{2j-1}(2j-1)!!.
\]
The odd part of $2j$ divides $(2j-1)!!$, so the integer on the left is divisible by $m$. When all residues are distinct this recovers the odd-modulus formula in~\cite{gg}. For a collision, take $m=3$ and $K=\{1,7\}$. Then $K_0=\{1,4\}$, so $F_K\equiv X^3 F_{\{1,4\}}$ even though $3\mid\Delta_K$.

\newpage
\section{An Appell extension of the shift law}
Let $\mathcal R=\Z[c_2,c_3,\ldots]$ with independent indeterminates and put
\[
 \sum_{n\ge0} A_n(X)\frac{t^n}{n!}
 =\exp\left(Xt+\sum_{j\ge2}c_j\frac{t^j}{j}\right),\qquad
 G_K=\Wr(A_k:k\in K)/\Delta_K.
\]
The choice $c_2=-1$, $c_j=0$ for $j>2$ gives the Hermite case. These are the Wronskian Appell polynomials of~\cite{bhss} with the indicated specialization.
\begin{theorem}
We have $G_K\in\mathcal R[X]$. With $m,K,K'$ as in Theorem~\ref{shift},
\[
 G_{K'}\equiv A_m G_K\pmod {m\mathcal R[X]} .
\]
\end{theorem}
\begin{proof}
Write $(a)_j=a(a-1)\cdots(a-j+1)$. Differentiating in $t$ gives
\[
 A_n=XA_{n-1}+\sum_{j=2}^n c_j(n-1)_{j-1}A_{n-j}\quad(n\ge1).
\]
Thus $A_n$ is monic in $\mathcal R[X]$. The recurrence gives $A_{m+n}\equiv A_m A_n\bmod m$ by induction on $n\ge0$. For $n\ge1$ every term with $j>n$ in the recurrence for $m+n$ has $m$ among the factors of $(m+n-1)_{j-1}$.

For $n\ge1$ put $R_n=A_{n-1}/A_n$. At infinity $R_n$ begins with $X^{-1}$ and satisfies
\[
 R_n=X^{-1}\left(1+X^{-1}\sum_{j=2}^n
 c_j(n-1)_{j-1}R_{n-1}\cdots R_{n-j+1}\right)^{-1}.
\]
Its Laurent coefficients are polynomials in $n$ over $\mathcal R$. Indeed a given order uses only bounded $j$ and strictly earlier orders of the ratios on the right. Substitute those coefficient polynomials at the shifted indices and sum up to that fixed bound. Extra terms for $j>n$ vanish by $(n-1)_{j-1}=0$. This proves the assertion inductively, without requiring ratios at nonpositive indices.

Differentiating the generating series in $X$ gives $A'_n=nA_{n-1}$. Thus $A_n^{(r)}/A_n=(n)_r R_n\cdots R_{n-r+1}$ for $n\ge r$, with the same polynomial coefficients extending to $0\le n<r$ by the zero factor. The alternating determinant argument of Theorem~\ref{shift} now applies to $G_K/\prod_{k\in K}A_k$ over $\mathcal R$. Multiplication by the monic product gives integrality and the shift congruence.
\end{proof}

\paragraph{Provenance.}
OpenAI Codex agents developed the arguments, drafted the manuscript and conducted internal checks. No proof assistant or external referee was involved.

\end{document}